\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{indentfirst}
\usepackage{enumitem}
\usepackage{color}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Conditional existence of Kulikov models},pdfauthor={Qiyue Tang}}
\setlist[enumerate]{itemsep=2pt,topsep=5pt,leftmargin=2.2em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\divisor}{\operatorname{div}}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbf P}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cI}{\mathcal I}
\newcommand{\cH}{\mathcal H}
\title{\bfseries Conditional existence of Kulikov models}
\author{Qiyue Tang}
\date{December 7, 2026}

\begin{document}
\maketitle
\begin{abstract}
\noindent Assuming semistable reduction by blow-ups after finite field extensions, we prove the Kulikov model existence conjecture for projective K3 surfaces over $p$-adic fields (Liedtke--Matsumoto, 2014). The semistable reduction input is stated as Theorem~D in the Resolution Lean project overview. The passage from a projective strictly semistable model to a Kulikov model uses Takamatsu--Yoshikawa's Theorem~5.12(2).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\tableofcontents

\section{Introduction}
Kulikov models describe degenerations of K3 surfaces through models with regular total space, reduced normal crossing special fibre and trivial relative canonical sheaf. The existence problem asks whether such a model can be obtained after a finite extension of a discretely valued field. Semistable reduction provides the local shape of the special fibre; a further birational construction provides the trivial canonical sheaf. In the arithmetic setting, proper algebraic spaces are the natural class of models.

The classical theory began with Kulikov's work on degenerations of K3 and Enriques surfaces in 1977 \cite{Kul77}, Persson's study of degenerations of algebraic surfaces \cite{Per77}, and the theorem of Persson and Pinkham in 1981 \cite{PP81}. For one-parameter projective families of complex K3 surfaces, this theory produces, after finite base change and modification, a semistable family with trivial canonical bundle. Its central fibres fall into the three familiar types: smooth K3 surfaces, Type II configurations with elliptic double curves, and Type III configurations of rational components. These models connect the geometry of the central fibre with the monodromy of the family.

Arithmetic models require control of both the special fibre and the singularities of the total space. Artin's simultaneous resolution theorem \cite{Art74} supplies an algebraic-space construction for families with rational double points. Its use explains the algebraic-space formulation of the Kulikov problem. Matsumoto's work on good reduction \cite{Mat15} also exhibits the relevance of this category. A chosen polarization on the generic fibre supplies a projective starting model, while the eventual model is required to be proper.

Kawamata developed the semistable minimal model program for threefolds in positive or mixed characteristic in 1994 \cite{Kaw94}; the treatment of index-one covers was subsequently corrected in \cite{Kaw99}. Nakkajima studied the lifting and geometry of simple normal crossing log K3 and log Enriques surfaces in mixed characteristic \cite{Nak00}. These works address the birational and logarithmic structures needed once an appropriate semistable model is available.

Semistable methods also enter Maulik's work on supersingular K3 surfaces \cite{Mau14} and arithmetic good-reduction criteria. In the characteristic-zero fraction-field setting, Liedtke and Matsumoto proved a semistable-model criterion for the existence of a model with trivial canonical sheaf when the residue characteristic differs from $2$ and $3$ \cite[Proposition 3.1]{LM18}. Chiarellotto and Lazda developed the theory of combinatorial degenerations and its applications to surfaces and Calabi--Yau threefolds~\cite{CL16}.

Takamatsu and Yoshikawa established the semistable threefold minimal model program over excellent Dedekind schemes without a restriction on residue characteristic \cite[Theorem 1.1]{TY23}. Their K3 application, Theorem 5.12(2), converts a projective strictly semistable scheme model into a Kulikov model after a finite separable extension. This includes residue characteristics $2$ and $3$ and applies in equal and mixed characteristic. The conversion used in this note is precisely their theorem.

We record its application to the semistable-reduction input stated in Hypothesis~\ref{hyp:sr}. That input asks for a finite field extension and a blow-up whose centre lies in the special fibre, with standard semistable charts on Zariski open subsets of the resulting scheme. It preserves the generic surface after extension of its ground field. The formulation is motivated by the resolution and semistable-reduction material made available on December 6, 2026 \cite{Res26}; here it enters as an explicit hypothesis.

The resulting conditional statement is Theorem~\ref{thm:main}. Its proof consists of the reduction to the published theorem and the verification of its hypotheses. We give these verifications in detail: the construction of a flat projective model, the behaviour of the valuation ring under an arbitrary finite field extension, the projectivity of the blow-up, and the precise local form of strict semistability. Section~\ref{sec:canonical} explains the standard vertical-divisor argument for canonical triviality and includes a local blow-up calculation.

\section{Semistable models and the conditional input}\label{sec:input}
Throughout Sections~\ref{sec:input}--\ref{sec:proof}, let $R$ be an excellent henselian discrete valuation ring, let $K=\Frac(R)$, and let $k$ be its perfect residue field. A K3 surface over $K$ means a smooth projective geometrically integral surface $X$ such that
\[
\omega_{X/K}\simeq\OO_X,
\qquad H^1(X,\OO_X)=0.
\]
For a finite extension $E/K$, write $R_E$ for the integral closure of $R$ in $E$, and $k_E$ for its residue field. Lemma~\ref{lem:base} proves that $R_E$ is an excellent henselian discrete valuation ring with perfect residue field. A model of $X$ over $R$ is a flat $R$-scheme or algebraic space, as specified, together with an identification of its generic fibre with $X$.

\begin{definition}\label{def:ss}
Let $A$ be a discrete valuation ring, with fraction field $F$ and uniformizer $\pi$. A flat finite-type $A$-scheme $\cY$ of pure relative dimension two is \emph{strictly semistable} if $\cY_F$ is smooth and every point of the special fibre has a Zariski open neighbourhood $U$ admitting an \emph{\'{e}tale} $A$-morphism
\begin{equation}\label{eq:ss-chart}
U\longrightarrow
\Spec A[x_0,x_1,x_2]/(x_0\cdots x_r-\pi),
\qquad 0\le r\le2.
\end{equation}
This is the local form of \cite[Definition 2.10]{TY23}. The special fibre is reduced, and its components and their intersections have the indicated transverse local form.
\end{definition}

\begin{definition}\label{def:kulikov}
A \emph{Kulikov model} of $X$ over $R$ is a proper flat algebraic space $\cX/R$ with $\cX_K\simeq X$ such that its special fibre is a scheme with smooth irreducible components, it admits an \'{e}tale cover by strictly semistable schemes, and
\begin{equation}\label{eq:canonical-trivial}
\omega_{\cX/R}\simeq\OO_{\cX}.
\end{equation}
Here $\omega_{\cX/R}$ denotes the relative dualizing sheaf. Strict semistability makes it invertible. This is the K3 case of the minimal strictly semistable model in \cite[Definition 5.11]{TY23}.
\end{definition}

\begin{hypothesis}[SR]\label{hyp:sr}
Let $\cZ/R$ be an integral projective flat scheme whose generic fibre is a smooth geometrically integral surface. There are a finite extension $E/K$ and a coherent ideal
\[
\cI\subset\OO_{\cZ_{R_E}},\qquad
V(\cI)\subset(\cZ_{R_E})_{k_E},
\]
where the containment is set-theoretic, such that the scheme
\[
\cY=\Bl_{\cI}(\cZ_{R_E})
\]
is regular and, for every point $y\in\cY$, there is a Zariski open neighbourhood $U$ of $y$ with an \'{e}tale $R_E$-morphism
\begin{equation}\label{eq:sr-chart}
U\longrightarrow
\Spec R_E[x_0,\ldots,x_r,y_1,\ldots,y_s]/
(x_0\cdots x_r-\pi_E)
\end{equation}
for some $r,s\ge0$ and a uniformizer $\pi_E$ of $R_E$.
\end{hypothesis}

The hypothesis is stated on the class of models needed below. The condition on $V(\cI)$ says that $\cI$ restricts to the unit ideal on the generic fibre; the blow-up therefore preserves that fibre. Finite extensions in SR are allowed to have an inseparable part.

\begin{theorem}[Conditional existence]\label{thm:main}
Assume Hypothesis~\ref{hyp:sr}. For every K3 surface $X/K$, there exist a finite extension $L/K$ and a Kulikov model $\cX/R_L$ of $X_L$. In particular, $\cX$ is regular, its special fibre is a reduced normal crossing scheme with smooth components, and its relative dualizing sheaf is trivial. The conclusion applies in every residue characteristic.
\end{theorem}

The published theorem used in its proof is the following.

\begin{theorem}[Takamatsu--Yoshikawa {\cite[Theorem 5.12(2)]{TY23}}]\label{thm:ty}
If a K3 surface over the fraction field of an excellent henselian discrete valuation ring with perfect residue field admits a projective strictly semistable scheme model, then it admits a Kulikov model after a finite separable extension of that fraction field.
\end{theorem}

The conclusion of Theorem~\ref{thm:ty} uses all the properties in Definition~\ref{def:kulikov}, including the scheme structure of the special fibre. It is the birational existence input to Theorem~\ref{thm:main}.

\section{Models over finite extensions}\label{sec:models}
\begin{lemma}\label{lem:base}
For a finite field extension $E/K$, the ring $R_E$ is finite over $R$ and is an excellent henselian discrete valuation ring with fraction field $E$ and perfect residue field $k_E$. For a finite tower $K\subset E\subset L$, the integral closure of $R_E$ in $L$ is $R_L$.
\end{lemma}
\begin{proof}
An excellent ring is Nagata \cite[Tag 07QV]{Stacks}. Thus $R_E$ is finite over $R$. It is a domain, being a subring of $E$. A finite algebra over a henselian local ring is a finite product of henselian local rings \cite[Tag 04GH]{Stacks}. A domain has no nontrivial idempotents, so this product has one factor. Hence $R_E$ is local and henselian.

Finiteness gives Noetherianity. The construction gives normality, and the dimension theorem for integral extensions gives $\dim R_E=\dim R=1$. A one-dimensional Noetherian normal local domain is a discrete valuation ring \cite[Tag 00PD]{Stacks}.

To identify its fraction field, take $e\in E$ and a monic equation
\[
e^d+c_1e^{d-1}+\cdots+c_d=0,
\qquad c_i\in K.
\]
Choose $0\ne a\in R$ with $a^ic_i\in R$ for all $i$. Then $ae$ satisfies a monic equation over $R$, so $ae\in R_E$. This proves $E=\Frac(R_E)$. Finite algebras over excellent rings are excellent. The residue field $k_E$ is finite over $k$ because $R_E$ is finite over $R$, and it is perfect because $k$ is perfect.

Finally, an element of $L$ integral over $R$ is integral over $R_E$ by the same monic equation. An element integral over $R_E$ is integral over $R$ by transitivity of integrality. The two integral closures in $L$ consequently coincide.
\end{proof}

\begin{lemma}\label{lem:closure}
The surface $X$ admits an integral projective flat model $\cZ/R$. For any discrete valuation ring $A$ extending $R$, the base change $\cZ_A$ is integral.
\end{lemma}
\begin{proof}
Choose a closed immersion $X\hookrightarrow\PP^N_K$. If $I$ is its homogeneous prime ideal, put
\[
J=I\cap R[T_0,\ldots,T_N],\qquad
\cZ=\Proj R[T_0,\ldots,T_N]/J.
\]
The quotient embeds into the domain $K[T_0,\ldots,T_N]/I$, and is therefore a domain. It follows that $\cZ$ is integral. Clearing denominators gives $J\,K[T_0,\ldots,T_N]=I$, so $\cZ_K=X$. The construction is the scheme-theoretic closure of $X$ in $\PP^N_R$, and gives projectivity. Its affine coordinate rings are $R$-torsion-free: they are domains in which nonzero elements of $R$ remain nonzero. A torsion-free module over a discrete valuation ring is flat \cite[Tag 0539]{Stacks}; equivalently, it is the filtered union of its finitely generated free submodules. Hence $\cZ/R$ is flat.

The scheme $\cZ_A$ is flat over $A$, and its generic fibre is integral because $X$ is geometrically integral. More generally, a flat scheme $W$ over a discrete valuation ring with integral generic fibre is integral. Indeed, for a nonempty affine open $\Spec B\subset W$, flatness makes multiplication by a uniformizer $\pi$ injective. Hence
\[
B\hookrightarrow B[1/\pi].
\]
The target is nonzero and is the coordinate ring of a nonempty open in the integral generic fibre. It is a domain, so $B$ is a domain. Every nonempty open of $W$ meets the generic fibre, which is therefore dense. The irreducibility of that fibre makes $W$ irreducible, and the preceding affine argument makes $W$ reduced. Applying this observation to $W=\cZ_A$ proves the assertion.
\end{proof}

\begin{lemma}\label{lem:blowup}
Let $Z$ be an integral projective scheme over a Noetherian affine scheme $S$, and let $\cI\subset\OO_Z$ be a coherent ideal equal to $\OO_Z$ on a dense open subset $V$. The scheme $Y=\Bl_{\cI}Z$ is integral and projective over $S$, and $Y\to Z$ is an isomorphism over $V$.
\end{lemma}
\begin{proof}
On an affine open $\Spec B\subset Z$, the Rees algebra is the graded subring
\[
\bigoplus_{n\ge0}I^nt^n\subset B[t],
\qquad I=\Gamma(\Spec B,\cI).
\]
For $0\ne a\in I$, the associated standard affine chart of its Proj has coordinate ring $B[I/a]\subset\Frac(B)$. These charts are integral and share the generic point of $Z$. They give the integrality of $Y$. Over $V$ the Rees algebra is $\OO_V[t]$, whose relative Proj is $V$.

For projectivity, choose an $S$-very ample invertible sheaf $\cH$ on $Z$. For sufficiently large $m$, the sheaf $\cI\otimes\cH^{\otimes m}$ is generated by finitely many global sections. The resulting surjection from $\OO_Z^{\oplus q}$ gives a surjection of graded algebras
\[
\OO_Z[U_1,\ldots,U_q]\twoheadrightarrow
\bigoplus_{n\ge0}\cI^n\otimes\cH^{\otimes mn}.
\]
Taking relative Proj gives a closed immersion into $\PP^{q-1}_Z$. Twisting the degree-$n$ term of a graded algebra by the $n$th tensor power of an invertible sheaf leaves its relative Proj unchanged. This follows by trivializing that sheaf: on overlaps the degree-zero ratios in every Proj chart are unchanged. Thus this relative Proj is $Y$. Consequently $Y\to Z$ is projective, as is its composite with $Z\to S$; see also \cite[Tag 02NS]{Stacks}.
\end{proof}

\begin{lemma}\label{lem:standard}
For integers $r,s\ge0$ and a discrete valuation ring $A$ with fraction field $F$ and uniformizer $\pi$, the scheme
\[
T_{r,s}=\Spec A[x_0,\ldots,x_r,y_1,\ldots,y_s]/(x_0\cdots x_r-\pi)
\]
is regular and flat over $A$, with smooth generic fibre of dimension $r+s$. Its special fibre is reduced with transverse coordinate components.
\end{lemma}
\begin{proof}
Set $M=x_0\cdots x_r$. Reducing monomials by $M=\pi$ expresses every class uniquely as an $A$-linear combination of monomials not divisible by $M$. For uniqueness, use a monomial order with $M$ as leading monomial of $M-\pi$. The leading monomial of any nonzero multiple of this monic polynomial is divisible by $M$. Hence no nonzero combination of the indicated remainder monomials belongs to its ideal. These monomials form an $A$-basis, proving flatness.

On the generic fibre all the $x_i$ are invertible. Eliminating $x_0$ gives
\[
(T_{r,s})_F\simeq
\Spec F[x_1^{\pm1},\ldots,x_r^{\pm1},y_1,\ldots,y_s].
\]
This is smooth of dimension $r+s$. On the special fibre the equation becomes $M=0$, a squarefree coordinate monomial. Its components are the affine hyperplanes $x_i=0$, and their intersections are coordinate subspaces.

For regularity at a point of the special fibre, localize the ambient polynomial ring at the corresponding prime. It is a regular local ring in which $\pi$ is part of a regular system of parameters. If at least two crossing variables vanish, then $M-\pi$ is congruent to $-\pi$ modulo the square of the maximal ideal. If just one crossing variable vanishes, that variable and $\pi$ are independent parameters, and the equation has a nonzero linear term in them. The equation therefore lies outside the square of the maximal ideal in either case. Its quotient is regular. The generic-fibre description proves regularity at the remaining points.
\end{proof}

\section{Proof of conditional existence}\label{sec:proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take the model $\cZ/R$ of Lemma~\ref{lem:closure}. It is integral, projective and flat, and its generic fibre is the given smooth geometrically integral surface $X$. Hypothesis~\ref{hyp:sr} therefore supplies a finite extension $E/K$ and a blow-up $b:\cY\to\cZ_{R_E}$ with the stated charts.

By Lemma~\ref{lem:base}, $R_E$ is excellent and henselian, its fraction field is $E$, and its residue field is perfect. Lemma~\ref{lem:closure} gives the integrality of $\cZ_{R_E}$. It is projective by base change. The ideal $\cI$ is the unit ideal on its generic fibre, so Lemma~\ref{lem:blowup} shows that $\cY$ is integral and projective over $R_E$ and that
\begin{equation}\label{eq:generic}
\cY_E\simeq X_E.
\end{equation}
The K3 conditions persist under this field extension: smoothness, projectivity and geometric integrality are preserved, the canonical line bundle pulls back, and coherent cohomology over a field commutes with extension of scalars. In particular, $H^1(X_E,\OO_{X_E})=0$.

Each chart \eqref{eq:sr-chart} is flat over $R_E$ by Lemma~\ref{lem:standard}. Since an \'{e}tale morphism is flat and flatness is local on the source, $\cY/R_E$ is flat. Let $U$ be a nonempty chart. Its generic fibre is nonempty, either by the flatness argument in Lemma~\ref{lem:closure} or because $\cY$ is integral and dominates $\Spec R_E$. The fibre $U_E$ is a nonempty open subset of $X_E$, and consequently has dimension two. Its \'{e}tale map to $(T_{r,s})_E$ has nonempty open image. Since that target is smooth of pure dimension $r+s$, we obtain
\[
r+s=2.
\]
Thus \eqref{eq:sr-chart} is exactly a chart of the form \eqref{eq:ss-chart}. Multiplying one crossing coordinate by a unit accommodates any choice of uniformizer. The scheme $\cY/R_E$ is therefore a projective strictly semistable model of $X_E$.

Apply Theorem~\ref{thm:ty} over $R_E$. It gives a finite separable extension $L/E$ and a Kulikov model of $X_L$ over the integral closure of $R_E$ in $L$. Lemma~\ref{lem:base} identifies this ring with $R_L$. The composite $L/K$ is finite, so the resulting proper algebraic space $\cX/R_L$ has the required generic fibre and trivial relative dualizing sheaf. Its special fibre is a scheme with smooth irreducible components by Definition~\ref{def:kulikov}. Regularity and the reduced normal crossing local form follow from its \'{e}tale semistable cover and Lemma~\ref{lem:standard}.
\end{proof}

\begin{remark}\label{rem:extension}
The construction gives a tower $K\subset E\subset L$ with $E/K$ finite and $L/E$ finite separable. Thus the conclusion uses a finite extension of $K$. When $K$ has characteristic zero, the composite extension is separable as well. The model furnished by the last step is a proper algebraic space, as specified in Definition~\ref{def:kulikov}.
\end{remark}

\section{Vertical divisors and the canonical sheaf}\label{sec:canonical}
We recall the standard argument for canonical triviality on a regular semistable model; see \cite[Lemma 4.7]{Mau14}. The cited lemma is numbered 4.6 in the arXiv version. In this section $R$ is a discrete valuation ring with uniformizer $\pi$, fraction field $K$ and residue field $k$.

\begin{lemma}\label{lem:vertical}
Let $f:\cZ\to\Spec R$ be projective and flat of relative dimension two, with $\cZ$ regular and integral. Suppose that
\[
F=\divisor_{\cZ}(\pi)=S_1+\cdots+S_n
\]
is a connected reduced simple normal crossing divisor. If a Cartier divisor $D$ is supported on $F$ and is $f$-nef, then $D=aF$ for an integer $a$. In particular, $\OO_{\cZ}(D)\simeq\OO_{\cZ}$.
\end{lemma}
\begin{proof}
Here $f$-nef means that the degree of $\OO_{\cZ}(D)$ on every integral proper curve in the special fibre is nonnegative. Since $\cZ$ is regular, each prime divisor $S_i$ is Cartier, and
\[
D=\sum_{i=1}^n a_iS_i,\qquad a_i\in\ZZ.
\]
Choose an $f$-very ample invertible sheaf $\cH$ and write $H_i=\cH|_{S_i}$. For a Cartier divisor $B$ on $\cZ$, intersection numbers with $B|_{S_i}$ mean intersection numbers with the restricted line bundle $\OO_{\cZ}(B)|_{S_i}$. For $i\ne j$, define
\[
w_{ij}=\deg_{S_i\cap S_j}(\cH|_{S_i\cap S_j}),
\]
with value zero for an empty intersection. The degree here is the sum of the degrees on the integral curve components, with their cycle multiplicities. The normal crossing condition makes each nonempty intersection a curve. Ampleness gives $w_{ij}>0$ precisely when $S_i\cap S_j\ne\varnothing$, and the definition gives $w_{ij}=w_{ji}$. Equivalently, $w_{ij}=(S_j|_{S_i}\cdot H_i)$ in the intersection pairing on the regular projective surface $S_i$.

The graph on $\{1,\ldots,n\}$ with edges $w_{ij}>0$ is connected. Otherwise, a partition into two nonempty sets of vertices with no edge between them would express $F$ as a disjoint union of two nonempty closed subsets. Both would also be open, contrary to connectedness.

Put $q_i=(D|_{S_i}\cdot H_i)$. To check $q_i\ge0$, take any nonzero section of the very ample sheaf $H_i$. On the integral surface $S_i$ its zero divisor is an effective curve cycle $\sum_\alpha n_\alpha C_\alpha$. Thus
\[
q_i=\sum_\alpha n_\alpha\deg_{C_\alpha}\OO_{\cZ}(D)\ge0.
\]
This uses an individual nonzero section and applies over finite residue fields as well.

Since $F$ is principal,
\[
0=(F|_{S_i}\cdot H_i)
=(S_i|_{S_i}\cdot H_i)+\sum_{j\ne i}w_{ij}.
\]
Consequently
\begin{equation}\label{eq:maximum}
q_i=a_i(S_i|_{S_i}\cdot H_i)+\sum_{j\ne i}a_jw_{ij}
=\sum_{j\ne i}w_{ij}(a_j-a_i).
\end{equation}
Choose $i$ with $a_i$ maximal. Every summand on the right is nonpositive, whereas $q_i\ge0$. Hence all positive-weight neighbours have coefficient $a_i$. Each such neighbour is also a maximum, so connectedness propagates this equality to every vertex. Writing the common integer as $a$, we obtain $D=aF$ as Weil divisors. The Cartier-to-Weil map on a regular integral scheme is injective, so this is also an equality of Cartier divisors. Finally $aF=\divisor(\pi^a)$.
\end{proof}

\begin{corollary}\label{cor:canonical}
Under the hypotheses of Lemma~\ref{lem:vertical}, suppose that $f$ is strictly semistable, that $\omega_{\cZ_K/K}\simeq\OO_{\cZ_K}$, and that $\omega_{\cZ/R}$ is $f$-nef. Then $\omega_{\cZ/R}\simeq\OO_{\cZ}$.
\end{corollary}
\begin{proof}
The standard semistable charts are flat hypersurfaces in schemes smooth over $R$. Hence $f$ is a flat local complete intersection morphism, its relative dualizing sheaf is invertible, and this sheaf restricts to the canonical sheaf on the generic fibre; see \cite[Tags 0C15 and 0C08]{Stacks}.

Choose a nowhere-vanishing section $\sigma$ of $\omega_{\cZ_K/K}$. It is a rational section of $\omega_{\cZ/R}$. Its Cartier divisor has no horizontal prime component, since the generic point of such a component lies in the generic fibre, where $\sigma$ is a local generator. All vertical prime divisors are components of $F$. Thus
\[
D=\divisor_{\cZ}(\sigma)=\sum_i a_iS_i,
\qquad a_i\in\ZZ,
\qquad\OO_{\cZ}(D)\simeq\omega_{\cZ/R}.
\]
It is $f$-nef by hypothesis. Lemma~\ref{lem:vertical} gives $D=aF$, and therefore $\omega_{\cZ/R}\simeq\OO_{\cZ}$. Explicitly, the section $\sigma/\pi^a$ has divisor zero and is a global generator: on each normal affine chart trivializing the line bundle, a rational function whose valuations and those of its inverse are nonnegative at every height-one prime is a unit.
\end{proof}

\begin{example}[A blow-up of a smooth model]\label{ex:blowup}
Let $k$ be algebraically closed, let $S/k$ be a K3 surface, and set $R=k[[t]]$. Take the smooth projective model $\mathcal W=S\times_k\Spec R$, a closed point $z\in S(k)$ in its special fibre, and the blow-up
\[
g:\widetilde{\mathcal W}=\Bl_z\mathcal W\longrightarrow\mathcal W.
\]
Write $E$ for the exceptional divisor and $S'$ for the strict transform of $S$. Then $\widetilde{\mathcal W}/R$ is regular, projective and strictly semistable, and
\begin{equation}\label{eq:blowup-canonical}
\divisor_{\widetilde{\mathcal W}}(t)=S'+E,
\qquad
\omega_{\widetilde{\mathcal W}/R}\simeq\OO_{\widetilde{\mathcal W}}(2E).
\end{equation}
For a line $\ell\subset E\simeq\PP^2_k$, the latter sheaf restricts to $\OO_\ell(-2)$.
\end{example}
\begin{proof}
Take \'{e}tale coordinates $u,v$ on a sufficiently small open neighbourhood of $z$ in $S$, with $z$ defined there by $(u,v)$. The centre in $\mathcal W$ is defined by $(t,u,v)$. Blow-up commutes with \'{e}tale base change, so its three charts are \'{e}tale over
\[
R[a,b],\qquad R[u,b,c]/(uc-t),\qquad R[v,a,c]/(vc-t),
\]
where respectively $(u,v)=(ta,tb)$, $(v,t)=(ub,uc)$, and $(u,t)=(va,vc)$. These are smooth or standard strictly semistable charts. They prove regularity and flatness and give the first formula in \eqref{eq:blowup-canonical}, with both multiplicities equal to one. Writing $\mathfrak m_z$ for the maximal ideal of $\OO_{\mathcal W,z}$, the exceptional divisor is
\[
E=\Proj\operatorname{gr}_{\mathfrak m_z}\OO_{\mathcal W,z}\simeq\PP^2_k.
\]
Also $S'\simeq\Bl_zS$, and $S'\cap E\simeq\PP^1_k$ is a transverse intersection. These components are smooth. Projectivity follows from Lemma~\ref{lem:blowup}.

Let $\sigma$ be a nowhere-vanishing two-form on $S$. Near $z$, write $\sigma=h\,du\wedge dv$, where $h$ is a unit on the chosen \'{e}tale neighbourhood. On the $t$-chart the relative differential $dt$ is zero, and
\[
g^*\sigma=(g^*h)t^2\,da\wedge db.
\]
The factor $g^*h$ is a unit. This chart meets the generic point of $E$, where $t$ is a local equation of $E$ and $da\wedge db$ generates the relative dualizing sheaf. Hence the order of $\sigma$ along $E$ is two. Outside $E$ the morphism is an isomorphism and $\sigma$ has neither zeros nor poles. Its divisor is therefore $2E$, which proves the second formula in \eqref{eq:blowup-canonical}.

Finally the blow-up tautological sheaf satisfies
\[
\OO_{\widetilde{\mathcal W}}(-E)|_E\simeq\OO_{\PP^2_k}(1).
\]
Restricting to a line gives $\omega_{\widetilde{\mathcal W}/R}|_\ell\simeq\OO_\ell(-2)$. The computation uses relative differentials and holds in every characteristic.
\end{proof}

\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:} \href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}
\end{document}